\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={A sharp coefficient bound and equality structure for quadratic representations of three-bit majority},pdfauthor={Robert Barritz},pdfsubject={Candidate mathematical results; historical novelty unresolved; version 1.0; revision 10}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Maj}{\operatorname{Maj}_3}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\massTH}{M_{\mathrm{TH}}}
\newcommand{\massHH}{M_{\mathrm{HH}}}
\newcommand{\massTT}{M_{\mathrm{TT}}}
\newcommand{\OO}{\mathcal O}
\newcommand{\EE}{\mathcal E}
\title{A sharp coefficient bound and equality structure\\
for quadratic representations of three-bit majority}
\author{Robert Barritz\\
\small Prepared with substantive AI assistance}
\date{Preprint, edition 1 (version 1.0), revision 10\\26 October 2026}
\begin{document}
\maketitle
\begin{abstract}
Consider a real quadratic polynomial in three terminal bits and any finite
number of hidden bits, whose minimum over the hidden bits is three-bit
majority. Constants and unary terms are uncharged. If \(M\) is the sum of
absolute original pair coefficients, and \(M_{\mathrm{HH}}\) and
\(M_{\mathrm{TT}}\) are its hidden--hidden and terminal--terminal portions, we
give an elementary certificate for
\(M\ge 6+\tfrac12M_{\mathrm{HH}}+M_{\mathrm{TT}}\).
With the constant six fixed, both coefficients are sharp. We characterize
every representation of
original total mass six: after hidden-bit complements, its active terms
are three-terminal stars with positive weights \(\delta_v\), of four
prescribed types, each type having total weight \(1/2\). Its nonisolated interaction graph is consequently
\(K_{3,N}\), with \(N\ge4\), and contains a terminal-rooted \(K_{3,4}\) subgraph.
The proof averages two families of assignments obtained by changing a terminal input
at each of four attaining assignments;
strict coefficient slack forces the equality support. The scalar bound is
equivalent to a sharp weighted coefficient bound for arbitrary ternary cubic
quadratization with visible quadratic terms uncharged. These conclusions
are consequences of earlier parity-gadget results with explicit reductions
and equality analysis; the contribution here is a direct proof on the original
coefficients. 
\end{abstract}
\noindent\textbf{Status.} Candidate results under AIM-R v2.6; historical novelty unresolved.

\section{Problem and statements}

Quadratization represents a Boolean function as the minimum of a quadratic
polynomial after auxiliary variables are introduced. Its resources can be
measured by the number of auxiliary variables, coefficient magnitudes, or
the interaction graph. These measures select different optimal
representations. Here the resource is the sum of absolute pair coefficients
on the \emph{original} labelled vertices. In particular, two hidden vertices
with identical values at selected minimizers remain distinct.

Let \(T=\{T_1,T_2,T_3\}\) be the terminal vertices and let \(U\) be any finite
set of hidden vertices. Write \(x_{T_j}=b_j\), \(x_v=h_v\) for \(v\in U\), and
\begin{equation}\label{eq:H}
 H(b,h)=c+\sum_{u\in T\cup U}a_u x_u+
             \sum_{\{u,v\}\subseteq T\cup U}\beta_{uv}x_ux_v .
\end{equation}
The polynomial is multilinear, all coefficients are real, and each unordered
pair occurs once, after aggregation of any contributions on that pair.
Define
\[
 \massTH=\sum_{\substack{u\in T\\v\in U}}|\beta_{uv}|,\qquad
 \massHH=\sum_{\{u,v\}\subseteq U}|\beta_{uv}|,\qquad
 \massTT=\sum_{\{u,v\}\subseteq T}|\beta_{uv}|,\qquad
 M=\massTH+\massHH+\massTT .
\]
Neither \(c\) nor the \(a_u\) is charged. Set
\[
 f(b)=\Maj(b)=
 \begin{cases}0,&\wt(b)\le1,\\1,&\wt(b)\ge2,\end{cases}
 \qquad
 \OO=\{001,010,100,111\},\quad
 \EE=\{000,011,101,110\}.
\]
The words in these sets list \(b_1b_2b_3\); thus \(\OO\) has odd Hamming
weight. Two useful identities are
\[
 f(b)=b_1b_2+b_1b_3+b_2b_3-2b_1b_2b_3
     =\frac{\wt(b)}2-\frac{\mathbf1_{\OO}(b)}2.
\]
A \emph{boundary} is a terminal assignment \(b\), and a \emph{contact}
is a full assignment \((b,h)\) with \(H(b,h)=f(b)\).
We use the following slightly weaker assumption than exact quadratization:
\begin{equation}\label{eq:assumptions}
 H(b,h)\ge f(b)\ \text{for all }b,h,\qquad
 \text{for each }i\in\OO\text{ there is }h^i\text{ with }H(i,h^i)=f(i).
\end{equation}
We call the first inequality in \eqref{eq:assumptions} the \emph{global majorant condition}.
Exact equality \(\min_hH(b,h)=f(b)\) on all eight terminal assignments
implies \eqref{eq:assumptions}. No sign, hidden-count, or connectivity assumption is imposed, and
hidden--hidden pair interactions are allowed. \begin{theorem}[Sharp coefficient bound]\label{thm:bound}
Every polynomial \eqref{eq:H} satisfying \eqref{eq:assumptions} obeys
\begin{equation}\label{eq:bound}
 M\ge6+\frac12\massHH+\massTT ,
 \qquad\text{equivalently}\qquad
 R:=\massTH+\frac12\massHH\ge6 .
\end{equation}
The constant six is attained. With that constant fixed, no inequality
\(M\ge6+a\massHH+c\massTT\) valid for all such polynomials can have
\(a>1/2\) or \(c>1\), even for exact quadratizations of \(f\).
\end{theorem}

For bits \(b\) and \(i\), Hamming distance is the affine function
\(\dist(b,i)=\sum_{j:i_j=0}b_j+\sum_{j:i_j=1}(1-b_j)\).

\begin{theorem}[All total-mass-six representations]\label{thm:equality}
Under \eqref{eq:assumptions}, \(M=6\) if and only if, after complementing some
hidden bits, there are disjoint nonempty sets \(A_i^+\), \(i\in\OO\), such that
\begin{equation}\label{eq:normal}
 H(b,h)=\frac{\wt(b)}2+
 \sum_{i\in\OO}\sum_{v\in A_i^+}\delta_v h_v\bigl(\dist(b,i)-1\bigr)
 +\sum_{z\in I}a_z h_z ,
 \qquad
 \delta_v>0,\quad\sum_{v\in A_i^+}\delta_v=\frac12,\quad a_z\ge0 .
\end{equation}
The superscript distinguishes these active sets from the full profile
classes \(A_i\) used below. The set \(I\) consists of the remaining isolated
hidden vertices; zero unary terms are allowed. Conversely every expression \eqref{eq:normal} has
\(\min_hH=f\) on all eight boundaries and \(M=6\).
\end{theorem}

We call a contribution \(\delta_v h_v(\dist(b,i)-1)\) in
\eqref{eq:normal} a \emph{star of type \(i\)}: its hidden vertex is joined
to all three terminals.

\begin{corollary}[Original interaction graph]\label{cor:graph}
For \(M=6\), the graph with an edge exactly when \(\beta_{uv}\ne0\), after
isolated vertices are removed, is \(K_{3,N}\) for some \(N\ge4\). In
particular it contains a \(K_{3,4}\) subgraph whose three-vertex part is
the original labelled terminal set.
\end{corollary}
\begin{proof}
In \eqref{eq:normal} every active hidden vertex has three nonzero pair
coefficients, all of magnitude \(\delta_v\), and there are no other edges.
Each of the four sets \(A_i^+\) is nonempty. Hidden complements preserve the
interaction graph.
\end{proof}

The full bound and classification also follow from earlier parity-gadget
results through explicit reductions and equality analysis \cite{TSSW}.
The contribution here is a direct proof on the original labelled variables.
Section~\ref{sec:antecedents} explains the antecedents and alternative routes
after the direct argument and its sharpness examples.

\paragraph{Proof idea.}
Choose four attaining assignments, one at each odd terminal input. A hidden
bit has only eight possible profiles on these assignments up to complement.
We compare two legal ways of flipping a terminal: flipping all vertices
with its profile, or flipping only the actual terminal. Their evaluation
functionals annihilate the free affine terms. A convex combination bounds
every original pair coefficient by its charged weight. A different convex
combination is strict except on edges joining a terminal to a hidden bit
whose profile, up to complement, is one at exactly one contact. Equality
therefore removes all other original interactions and makes the comparison
assignments attain \(f\) at their terminal inputs; elementary affine interpolation determines the remaining fields.

\section{Two evaluation functionals}\label{sec:functionals}

Choose \(X_i=(i,h^i)\) as in \eqref{eq:assumptions}. The profile of a vertex
is its four values on the rows \(X_i\), \(i\in\OO\). Complementing a hidden
bit multiplies each incident pair coefficient by \(-1\) and alters only
free affine coefficients. It preserves every absolute pair coefficient.

Complement weight-three and weight-four hidden profiles to weights one and
zero. For weight two, choose the representative equal to a terminal profile
\(i\mapsto i_j\). This is possible and unique among the three terminal
profiles. Consequently the actual vertices partition into
\[
 C_j=\{T_j\}\cup B_j\quad(j=1,2,3),\qquad
 A_i\quad(i\in\OO),\qquad C_0 .
\]
The vertices of \(B_j\) have profile \(i_j\), those of \(A_i\) are one on
row \(i\) and zero on the other three rows, and those of \(C_0\) are zero
on all four rows. This is a classification of profiles, not identification
of vertices. A \emph{balanced} profile means one of the terminal-type
profiles in \(C_j\); a \emph{singleton} profile means one in \(A_i\).
A vertex's \emph{labels} below mean its values at the four contacts \(X_i\).

Let \(V_{ij}\) be \(X_i\) with every vertex of \(C_j\) flipped, and let
\(W_{ij}\) be \(X_i\) with only \(T_j\) flipped. Both have terminal boundary
\(i\oplus e_j\in\EE\). We call these twenty-four indexed full assignments
\emph{competitors}; these indexed names need not denote distinct assignments.
The linear functionals \(D\) and \(E\) below are distinct from the boundary
set \(\EE\). For any polynomial \(P\), define
\begin{align*}
 D(P)&=\sum_{i\in\OO}\sum_{j=1}^3P(V_{ij})-3\sum_{i\in\OO}P(X_i),\\
 E(P)&=\sum_{i\in\OO}\sum_{j=1}^3P(W_{ij})-3\sum_{i\in\OO}P(X_i).
\end{align*}
For the polynomial \(H\), put
\[
 r^V_{ij}=H(V_{ij})-f(i\oplus e_j)\ge0,\qquad
 r^W_{ij}=H(W_{ij})-f(i\oplus e_j)\ge0 .
\]
Each even boundary has three odd neighbors. Since
\(\sum_{i\in\OO}f(i)=1\) and \(\sum_{b\in\EE}f(b)=3\),
\begin{equation}\label{eq:values}
 D(H)=6+\sum_{i,j}r^V_{ij},\qquad
 E(H)=6+\sum_{i,j}r^W_{ij}.
\end{equation}

\begin{lemma}[Complete original-pair table]\label{lem:table}
Both \(D\) and \(E\) vanish on constants and unary monomials. If
\(\sigma_{ji}=1-2i_j\), their values on pair monomials are
\[
\begin{array}{lll}
\toprule
\text{original pair}&D(x_ux_v)&E(x_ux_v)\\
\midrule
T_j\text{--}v,\ v\in A_i&\sigma_{ji}&\sigma_{ji}\\
u\text{--}v,\ u\in B_j,\ v\in A_i&\sigma_{ji}&0\\
T_j\text{--}v,\ v\in B_j&0&-2\\
\text{every other original pair}&0&0\\
\bottomrule
\end{array}
\]
The table holds for every multiplicity, including distinct vertices with
identical profiles.
\end{lemma}
\begin{proof}
On the four odd rows,
\(\sum_i i_j=2\) and \(\sum_i i_ji_k=1\) for \(j\ne k\).
Every unary in a class \(C_j\), including the terminal unary \(b_j\),
is flipped on one of the three competitors per row; its sum there is \(\sum_i(1+i_j)=6=3\sum_i i_j\). Singleton and zero hidden
profiles are unchanged by \(D\). For \(E\), hidden unaries are unchanged
and a terminal unary changes by \(\sum_i(1-2i_j)=0\).
Constants cancel because there are twelve competitors and four contacts
of weight three.

For a balanced/singleton pair, the contact product is \(i_j\) on its
unique nonzero row. Its three \(V\) values sum to \(1+i_j\), so its \(D\)
value is \(1-2i_j\). For example \(i=001,j=1\) gives \(+1\), while
\(i=001,j=3\) gives \(-1\).
A pair in the same balanced class is always flipped together; its product
on these rows is the corresponding unary, so \(D=0\).
For distinct balanced classes the three products sum to
\(i_j+i_k-i_ji_k\); after subtracting the contact contribution, the total
is \((2+2-1)-3\cdot1=0\). Products of singleton/zero profiles are unchanged or zero.
These cases exhaust \(D\). In row order \(001,010,100,111\), take
\(u\in B_1\) of profile \(0011\) and \(v\in A_{001}\) of profile
\(1000\). Both \(T_1\text{--}v\) and \(u\text{--}v\) have \(D=1\),
but their \(E\) values are respectively one and zero; also
\((D(b_1h_u),E(b_1h_u))=(0,-2)\).

For \(E\), hidden--hidden products are unchanged. For a terminal \(T_j\)
and hidden profile \(z_i\), the value is
\(\sum_i(1-2i_j)z_i\). It is \(\sigma_{ji}\) for a singleton,
\(-2\) for \(z_i=i_j\), and zero for \(z_i=i_k\), \(k\ne j\), or zero.
A terminal--terminal pair has value
\(\sum_i(i_j+i_k-4i_ji_k)=0\).
Every calculation is on the given original pair; no coefficients have
been summed across different pairs.
\end{proof}

\section{The gap identity and equality support}\label{sec:gap}

For \(0\le\theta\le1/2\), let
\(\Lambda_\theta=(1-\theta)D+\theta E\), and let
\(d^\theta_{uv}=\Lambda_\theta(x_ux_v)\).
The nonzero columns in Lemma~\ref{lem:table} become, respectively,
\[
 \sigma_{ji},\qquad (1-\theta)\sigma_{ji},\qquad -2\theta .
\]
In particular \(|d^\theta_{uv}|\le1\). Affine annihilation,
linearity and \eqref{eq:values} give the exact identity
\begin{equation}\label{eq:gap}
 M-6=
 \sum_{\{u,v\}}\bigl(|\beta_{uv}|-d^\theta_{uv}\beta_{uv}\bigr)
 +(1-\theta)\sum_{i,j}r^V_{ij}
 +\theta\sum_{i,j}r^W_{ij}.
\end{equation}
Every term on the right is nonnegative. This is the elementary dual
certificate; it does not require an external duality theorem.

At \(\theta=1/2\), every hidden--hidden column has magnitude at most
\(1/2\), and every terminal--terminal column is zero. Thus the pair sum
in \eqref{eq:gap} is at least \(\massHH/2+\massTT\). This proves
\eqref{eq:bound}; sharpness is shown in Section~\ref{sec:sharp}.

More generally, put \(\varepsilon_b=\min_hH(b,h)-f(b)\ge0\) for
\(b\in\EE\). Each even boundary occurs three times in each competitor
family, and every corresponding slack is at least \(\varepsilon_b\).
Equation~\eqref{eq:gap} at \(\theta=1/2\) therefore gives
\begin{equation}\label{eq:even-excess}
 M\ge6+\frac12\massHH+\massTT+3\sum_{b\in\EE}\varepsilon_b,
 \qquad R\ge6+3\sum_{b\in\EE}\varepsilon_b.
\end{equation}

Suppose now that \(M=6\). At \(\theta=1/3\), the only columns of magnitude
one are the pairs \(T_j\text{--}A_i\); all other columns have magnitude
at most \(2/3\). Their individual gaps are at least
\(|\beta_{uv}|/3\). Equation~\eqref{eq:gap} therefore forces
\begin{equation}\label{eq:support}
 \beta_{uv}=0\ \text{off }T_j\text{--}A_i,\qquad
 \sigma_{ji}\beta_{T_jv}\ge0\ (v\in A_i),\qquad
 r^V_{ij}=r^W_{ij}=0\ \text{for all }i,j.
\end{equation}
This uses only the positively weighted competitor slacks in
\eqref{eq:gap}; slacks at other assignments are not asserted to vanish.
In particular, all original hidden--hidden and terminal--terminal
coefficients are zero.

We finish the necessity in Theorem~\ref{thm:equality}. The surviving
polynomial is
\[
 H(b,h)=p(b)+\sum_{v\in U}h_v\ell_v(b),
\]
where \(p\) and each \(\ell_v\) are affine in \(b\). The coefficient
\(\ell_v\) of \(h_v\) is its \emph{field}. There are now no hidden--hidden
pair interactions, so minimization separates:
\[
 \min_hH(b,h)=p(b)+\sum_{v\in U}\min\{0,\ell_v(b)\}.
\]
For \(v\in A_i\), consider an even neighbor
\(\eta=i\oplus e_j\). The tight assignment \(V_{ij}\) has \(h_v=1\).
The same \(\eta\) has another odd neighbor \(k\ne i\), and the corresponding
tight assignment \(V_{km}\), where \(\eta=k\oplus e_m\), has \(h_v=0\).
Both are minimizing assignments: the global majorant prevents a value
below \(f(\eta)\). With no hidden--hidden interactions, both choices of
\(h_v\) can minimize only if \(\ell_v(\eta)=0\).

The three even neighbors of \(i\) are affinely independent points of
the plane \(\dist(b,i)=1\). The space of affine functions vanishing there
is one-dimensional, so
\[
 \ell_v(b)=\delta_v\bigl(\dist(b,i)-1\bigr).
\]
Its \(j\)-th pair coefficient is \(\delta_v\sigma_{ji}\).
The signs in \eqref{eq:support} give \(\delta_v\ge0\).
Set \(A_i^+=\{v\in A_i:\delta_v>0\}\). A zero value gives an
isolated zero field and can be put in \(I\).
A \(C_0\) vertex is isolated and has nonnegative unary coefficient,
because its chosen odd labels are zero. An isolated \(B_j\) vertex has
zero unary coefficient, since both its labels occur at odd contacts.
Thus every remaining isolated term has zero minimum and, after the
already chosen complements, the form stated in \eqref{eq:normal}.

At every even boundary \(\eta\), each surviving star field is nonnegative:
its distance from an odd \(i\) is one or three. Setting all hidden bits
to zero consequently minimizes \(H\) there. Every even boundary already
has a tight competitor by \eqref{eq:support}, hence \(p(\eta)=f(\eta)\) on
\(\EE\). Those four points are affinely independent; their values give
\(p(b)=\wt(b)/2\): writing
\(p=\gamma_0+\gamma_1b_1+\gamma_2b_2+\gamma_3b_3\) gives
\(\gamma_0=0\) and
\(\gamma_2+\gamma_3=\gamma_1+\gamma_3=\gamma_1+\gamma_2=1\). Finally put
\(\Delta_i=\sum_{v\in A_i^+}\delta_v\). At the odd contact \(i\), only
stars of type \(i\) are active with negative field, giving
\[
 f(i)=\frac{\wt(i)}2-\Delta_i,\qquad \Delta_i=\frac12 .
\]
This proves the necessity.

Conversely, minimizing \eqref{eq:normal} gives \(\wt(b)/2=f(b)\) at
even \(b\). At odd \(i\), exactly its own star type has negative field
and subtracts \(1/2\), again giving \(f(i)\). The isolated terms have
minimum zero. Its pair mass is
\(3\sum_i\sum_{v\in A_i^+}\delta_v=6\), proving the converse.

\section{Sharpness and a distinction between equality problems}
\label{sec:sharp}

Taking one hidden vertex of weight \(1/2\) in each of the four types
in \eqref{eq:normal} attains \(M=6\).
For the hidden--hidden premium, it is convenient to use spins in
\(\{-1,1\}\). Under \(b_j=(s_j+1)/2\), with the analogous substitution
for hidden bits, the quadratic
\[
 Q(s,t)=4H((s+1)/2,(t+1)/2)-2-s_1-s_2-s_3
\]
has the same pair coefficients as \(H\). The identity
\[
 4f((s+1)/2)-2-s_1-s_2-s_3=-s_1s_2s_3
\]
shows that \(\min_hH=f\) is equivalent to \(\min_tQ=-s_1s_2s_3\).
Let
\[
 \mathcal R=\{(1,1,-1),(1,-1,1),(-1,1,1),(-1,-1,-1)\},\qquad
 Q_0(s,t)=3+\frac12\sum_{r\in\mathcal R}t_r(1+r\cdot s).
\]
If \(s_1s_2s_3=1\), the four values \(1+r\cdot s\) are
\(2,2,2,-2\); otherwise they are \(4,0,0,0\).
Thus \(\min_tQ_0=-s_1s_2s_3\).
Introduce a hidden spin \(\tau\) and replace \(s_1\) in \(Q_0\) by \(\tau\):
\[
 Q_1(s,\tau,t)=Q_0((\tau,s_2,s_3),t)+1-\tau s_1 .
\]
The terminal-replacement edge has an antecedent in the negated-parity
construction of \cite[Claim~3.8.5]{BGS3}; the following two-point
minimization establishes the signed version used here.
After minimizing the old hidden spins,
\[
 \min_{\tau,t}Q_1
 =1-|s_2s_3+s_1|=-s_1s_2s_3 .
\]
Here \(|s_2s_3+s_1|=1+s_1s_2s_3\), since the absolute value is two
or zero according as the terminal product is positive or negative.
Its original pair masses are \(\massTH=5,\massHH=2,\massTT=0\), hence \(M=7\).
Indeed the four former \(s_1\)--\(t_r\) edges become hidden--hidden
edges of total mass two; eight terminal--\(t_r\) edges have total
mass four; the new terminal--\(\tau\) edge has mass one.
The reverse Boolean normalization preserves this ledger.
Consequently \(M-6=\massHH/2=1\), proving sharpness of the coefficient \(1/2\).

The negative-cubic reduction of Kolmogorov and Zabih
\cite[Section~5.1, Case~1, Fig.~3(a) and Table~8]{KZ}, also covered by Freedman and Drineas's
general negative-monomial reduction
\cite[author manuscript, Section~2.4, Eq.~(5)]{FD}, applied to the cubic
term of \(f\), gives
\begin{equation}\label{eq:H9}
 H_9(b,z)=b_1b_2+b_1b_3+b_2b_3+2z(2-b_1-b_2-b_3).
\end{equation}
At terminal weights \(0,1,2,3\), the minimum of \(H_9\) is respectively \(0,0,1,1\).
It has \(\massTH=6,\massHH=0,\massTT=3,M=9\), so \(M-6=\massTT\) proves
sharpness of the terminal--terminal coefficient.
Since the \(Q_1\) example has \(\massTT=0\) and \(H_9\) has
\(\massHH=0\), lowering one premium cannot compensate for raising the
other when the constant remains six. This also separates the two equality questions: \(R=6\) does \emph{not}
force the normal form of Theorem~\ref{thm:equality}, whose hypothesis is
original total mass \(M=6\). In particular, \eqref{eq:H9} uses only one
hidden bit, whereas total mass six requires at least four active hidden bits.

\section{Equivalent scalar formulations}\label{sec:scalar}

\begin{corollary}[Ternary cubic quadratization]\label{cor:cubic}
Let \(g(b)=q(b)+a_{123}b_1b_2b_3\), where \(\deg q\le2\).
Among all exact finite real quadratizations of \(g\), the minimum of
\(R=\massTH+\massHH/2\), with terminal--terminal terms uncharged, is
\(3|a_{123}|\).
\end{corollary}
\begin{proof}
For \(a_{123}=-\lambda<0\), an exact quadratization \(G\) gives the
majority representation
\[
 K=\frac2\lambda(G-q)+b_1b_2+b_1b_3+b_2b_3,\qquad
 R(K)=\frac2\lambda R(G).
\]
Theorem~\ref{thm:bound} gives \(R(G)\ge3\lambda\).
For a positive cubic coefficient, complementing one terminal changes
its sign; the induced quadratic joins \(q\), while all charged pair
magnitudes are preserved. The construction
\[
 \min_{z\in\{0,1\}}\lambda z(2-b_1-b_2-b_3)
       =-\lambda b_1b_2b_3
\]
attains \(3\lambda\); add \(q\) and undo the complement as needed.
For \(a_{123}=0\), \(q\) itself attains zero.
\end{proof}

Conversely, for any \(H\) satisfying \eqref{eq:assumptions}, let
\(g(b)=\min_hH(b,h)\). Then \(g=f\) on \(\OO\) and
\(g(b)=f(b)+\varepsilon_b\) on \(\EE\), so its unique multilinear cubic
coefficient is
\[
 a_{123}(g)=\sum_{b\in\{0,1\}^3}(-1)^{3-\wt(b)}g(b)
          =-2-\sum_{b\in\EE}\varepsilon_b.
\]
Applying Corollary~\ref{cor:cubic} to this exact quadratization of \(g\)
recovers \eqref{eq:even-excess}, and hence \eqref{eq:bound}, under the
weaker contact assumption as well. This supplies the reverse implication
in the scalar equivalence.

For completeness, the cut normalization can be made explicit without
merging vertices. Fix a reference bit \(x_0=0\) and write
\(d_{uv}=x_u\mathbin{\mathrm{xor}}x_v\). The original quadratic has
nonreference cut coefficients \(w_{uv}=-\beta_{uv}/2\); reference-edge
coefficients absorb the free unaries. Thus the majority cut resource is
\[
 \sum_{\mathrm{TH}}|w_{uv}|+\frac12\sum_{\mathrm{HH}}|w_{uv}|\ge3 .
\]
For an exact majority quadratization, homogenize the spin fields of
\(Q\) with a reference spin \(s_0\). The resulting exact four-terminal
response is \(-s_0s_1s_2s_3\);
replacing every nonreference spin \(s_u\) by \(s_0s_u\) reduces either
reference value to \(s_0=1\), with the same nonreference pair coefficients.
The spin-to-cut map has nonreference coefficients
\(\widetilde w_{uv}=-2\beta_{uv}\), so that normalization has lower
budget twelve. Reference-incident edges remain uncharged in both statements.

\section{Relation to earlier results}\label{sec:antecedents}

The four-star attaining construction is accounted for by the twelve-clause
parity gadget of Bellare, Goldreich and Sudan \cite[Lemma~4.9 and Fig.~11]{BGS},
after affine normalization. Splitting its positive star weights gives the
sufficient family in \eqref{eq:normal}. The necessity and weighted bounds also
follow from earlier results with the explicit deductions supplied in the support.
The preceding proof establishes them directly, without those deductions.

\paragraph{Parity-gadget bounds.}
For any real \(\alpha\), put \(L_\alpha=\alpha-1+\wt(b)-2H\).
Then \eqref{eq:assumptions} gives exactly the contact inequalities of an
ordinary gadget for odd parity: \(\max_hL_\alpha=\alpha\) on \(\OO\) and
\(\max_hL_\alpha\le\alpha-1\) on \(\EE\). This is the
\(S\)-partial condition with \(S\) the satisfying set
\cite[Definition~3.3 and Proposition~3.4]{TSSW}; exact quadratization gives
the strict contact condition. Here \(L_\alpha\) is a signed quadratic, not
a specified nonnegative constraint sum, and the paid resource differs.

The bare inequality \(M\ge6\) follows from
\cite[Definition~2.5 and Theorem~7.2]{TSSW}, together with the explicit
conversion detailed in the accompanying derivation guide.
First complement each hidden bit whose four contact values are all one,
then fix every hidden bit with constant contact values at zero. Let \(M'\)
be the total pair mass after this restriction; then \(M'\le M\).
The conversion represents the resulting normalized quadratic by nonnegative
binary clauses with no unit clauses or pair cancellation and total weight
\(W=2M'\le2M\).
Theorem~7.2 gives attained satisfied weight \(\alpha\ge11\), while a
majority-of-three argument gives \(W-\alpha\ge1\). Specifically, take
the coordinatewise majority of each three of the four odd contacts. Their
terminal boundaries are the four even inputs. For any binary clause, its
number of falsifications on these four new assignments is at most twice
its number on the contacts. Nonnegative clause weights therefore give
\(4(W-\alpha+1)\le8(W-\alpha)\). The clause-count argument and the
conversion are detailed in derivation note 05, Steps 2--4.
The field representation used in the conversion also follows from strong
persistency \cite[Theorem~8, attributed there to Hammer, Hansen and
Simeone (1984)]{BHsurvey}; the supplement gives the coefficient-preserving
posiform derivation and an alternative direct clamping proof.

This route yields more than the bare bound. Put
\(\varepsilon_b=\min_hH(b,h)-f(b)\) for \(b\in\EE\).
Average the four even terminal translations with separate hidden copies
and the affine correction preserving \(f\). Their terminal--terminal
coefficients cancel, their terminal--hidden and hidden--hidden masses
are preserved, and their even excess becomes the constant
\(\mu=\tfrac14\sum_{b\in\EE}\varepsilon_b\).
An affine correction followed by division by \(1+2\mu\) gives an exact
majority quadratization of mass
\((\massTH+\massHH)/(1+2\mu)\). Applying the bare bound therefore gives
\[
 M\ge6+\massTT+3\sum_{b\in\EE}\varepsilon_b .
\]

The full hidden--hidden half-premium can be derived from TSSW's ordinary
parity-to-2CSP optimum five \cite[Lemma~4.9 and Section~4.3]{TSSW}, its
fixed-witness linear program, and an estimate on the original coefficients.
Equality analysis gives the complete original-vertex mass-six family.
A separate equality argument starts from the parity-to-2SAT bound eleven
and retains each hidden field. The support gives both deductions in full;
these attributions concern mathematical implications, while historical
publication priority remains unresolved.

\paragraph{Choice of comparison assignments.}
TSSW's Theorem~7.2 concerns parity-to-2SAT gadgets and gives \(\alpha\ge11\)
using DUAL1. Theorem~7.4 concerns parity-to-SAT gadgets and gives
\(\alpha\ge4\) using DUAL2. We use the explicitly printed assignments in
DUAL2 because they compare satisfying inputs with their Hamming neighbors
using the same witness, exactly the comparison used in Section~\ref{sec:functionals}.
The displayed DUAL2 proof uses \(\mathrm{PC}_0\), whose satisfying inputs
are even; complementing one terminal carries them to \(\OO\).
In the witness-column identification, vertices with the same four contact
values are identified, including hidden copies of a terminal. After hidden
complements, flipping terminal \(j\) in that quotient thus flips all of
\(C_j\) in the original graph, giving \(V_{ij}\).
The assignments \(W_{ij}\) instead flip the terminal on the original,
unmerged variables. Their multipliers and cancellation of affine terms
are computed directly in Lemma~\ref{lem:table}; the numerical bound four
is not used in the coefficient proof.

\paragraph{Optional finite reduction.}
Adapting the witness-column substitution of
\cite[Section~3, Lemma~3.7]{TSSW}, stated there for the performance of
nonnegative constraint gadgets, gives a finite reduction for our scalar
bounds. Merge only hidden vertices with the same complement-normalized
profile of Section~\ref{sec:functionals}
(restrict to assignments with \(h_u=h_v\)), and pin \(C_0\) to zero. These
restrictions preserve the majorant and all four contacts. TH and HH
coefficients sum within their respective categories, TT remains fixed,
and internal pairs become free unaries. The triangle inequality therefore
makes both \(M\) and \(R\) nonincreasing, leaving at most seven hidden
vertices (three balanced and four singleton types). For \(M\) alone,
also identifying each balanced copy with its terminal leaves at most four
hidden vertices. That last identification can increase \(R\), so it is
not used for its reduction. These restrictions need not preserve even
attainment or the original graph. We retain original vertices in the direct proof to
prove the universal equality classification, rather than lift it from a
quotient. Neither theorem uses this reduction: the gap identity in Section~\ref{sec:gap}
proves the bound directly for every hidden count.

\paragraph{The one-hidden-bit construction as a weighted cut.}
An equivalent weighted-\(K_5\) cut gadget and its fixed-graph response
proof already appear in \cite[Claim~3.8.4]{BGS3}; see also
\cite[Claim~4.17]{BGS}. To check the equivalence, put
\(b=(1+s)/2\), \(z=(1+t)/2\), \(S=s_1+s_2+s_3\) and
\(Q_9=4H_9(b,z)-2-S\). Then
\begin{align*}
 Q_9&=3-S+2t+\sum_{j<k}s_js_k-2tS,\\
 Q_9-3&=\sum_{u<v}w_uw_v\rho_u\rho_v,
 \quad \rho=(s_1,s_2,s_3,-1,-t),\quad w=(1,1,1,1,2),\\
 C&=\sum_{u<v}w_uw_v\frac{1-\rho_u\rho_v}{2},
 \qquad 2C=17-Q_9 .
\end{align*}
Thus \(C\) is the weighted-\(K_5\) cut with total edge weight fourteen.
The indicator that terminal \(j\) is on the reference side is
\(1-b_j\). Maximizing gives nine on \(\OO\) and eight on \(\EE\).
Doubling these positive cut weights gives free reference-incident
weight ten and remaining weight eighteen \(=2M(H_9)\), matching the
nonreference absolute units \(|\widetilde w_{uv}|=2|\beta_{uv}|\) of Section~\ref{sec:scalar}.

\paragraph{Other coefficient and cut certificates.}
Classical nonnegative-quadratic cones, evaluated local majorants and
triangle/pentagonal cut inequalities provide alternative certificates
\cite{BLcones,BLSreport,AvisIto}. The support gives their explicit polynomial
and cut dictionaries. Cut/Boolean-quadric correspondences and simultaneous
facet lifting provide related context \cite{BH,SLA,Lee}. Exact editions,
source-reading limits and the unresolved historical-publication question
are recorded in the accompanying report. These optional certificates are
not premises of the direct proof.

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
The results concern arbitrary finite real multilinear Boolean quadratics,
three distinguished labelled terminals, free affine terms, and aggregation
only on each original pair before absolute values are taken.
The proof of the bound and total-mass-six classification actually uses only
the majorant and four odd contacts in \eqref{eq:assumptions}.
Neither the absence of hidden--hidden pair interactions nor even-boundary
attainment is a premise; both follow at total mass six. The scalar cubic corollary concerns
a different resource with all visible quadratic terms free. We do not
classify every optimizer with \(R=6\), nor equality throughout the
quantitative inequality, and we make no assertion for more terminal
variables. These are separate extension questions.

\paragraph{Research standard, status and verification.}
The principal results have candidate status under AIM-R v2.6 \cite{AIMR};
they have not met its established-status verification threshold.
The substantive support is the written profile calculation, nonnegative
gap identity, affine interpolation and explicit attaining examples.
The profile calculation covers every original pair uniformly in the hidden
count. Finite controls corroborate formulas and constructions.
The full bound and classification also follow from the earlier results
discussed in Section~\ref{sec:antecedents}. An earlier published evaluation
of the complete minimum family remains unverified; historical novelty is
unresolved and no priority claim is made. Exact source-reading scopes and
verification coverage are in the accompanying \emph{Verification and
Reproducibility Report}, version~1.0.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex materially assisted the investigation, proof development,
literature comparison, checking and exposition.
Claude (Anthropic) provided adversarial AI review of earlier drafts and
selected supporting material; the accompanying report records its scope
and findings.
The author directed the research scope and requested its reviews, and
retains responsibility for release decisions and corrections.
The author confirms that this work has received no expert human review.
No human mathematical verification is claimed. The arguments are not formalized.

\paragraph{Tools and computational resources.}
The supporting Python controls use exact rational and coefficient arithmetic
for specified small checks; they do not replace the universal written proof.
LaTeX compilation and PDF inspection check presentation. This editorial
edition carries earlier mathematical reviews at their actual scopes.
Its finite controls corroborate formulas and constructions; they do not
provide exhaustive verification of the general real-coefficient theorem.
Inspecting the proof requires no solver, network or external AI service.

\paragraph{Reproducibility and supporting material.}
The article and source are accompanied by
the following support archive and its entry guide and report:
\begin{quote}\small\ttfamily
majority-coefficient-public-support-v1.0.zip\\
README.txt\\
\nolinkurl{VERIFICATION_AND_REPRODUCIBILITY_REPORT.txt}\\
\nolinkurl{PUBLIC_RESEARCH_ASSURANCE_RECORD.txt}
\end{quote}
They identify the exact editions, carried evidence and affected checks.

\paragraph{Reuse and declarations.}
Original text and original support use CC0~1.0, subject to third-party rights.
The author is an independent researcher, reports no external funding,
and declares no competing interests.
The accompanying Research Control Sheet records the declaration and
publication requirements separately from mathematical assurance.

\paragraph{Corrections.}
Reports should identify
the public version, revision number and affected statement or equation.
They may be submitted at
\href{https://tally.so/r/XxVr7O}{https://tally.so/r/XxVr7O}.
Earlier editions are preserved and substantive corrections recorded with
their versioned dispositions.

\end{document}